\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\title{Certified Approximation of Random Sequential\\ Adsorption via Discrete Moment Problems}
\author{Ayu Tukimiya}\date{}
\newcommand{\latticebounds}{%
\begin{aligned}
0.364121811276401252 &\le \rho_{\mathrm{square}}    \le 0.364148474771821777,\\
0.379139426567828750 &\le \rho_{\mathrm{honeycomb}} \le 0.379139484661390858.
\end{aligned}}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
We bound the saturation density of random sequential adsorption
with nearest-neighbor exclusion. For the square and honeycomb lattices,
respectively, our bounds are
\[
\latticebounds
\]
The endpoints are rounded outwards.
We are unaware of sharper rigorous bounds on the saturation density
of either lattice.

The key step is to express the density as $\E[1/K]$ for a positive
integer $K$ whose moments are given by the initial derivatives of the
vacancy probability. This converts the extrapolation to infinite time
into a discrete moment problem. For maximum degree $d\ge3$, the largest
width compatible with $N$ derivatives and all degree-based factorial
moment bounds has $N$th root tending to $(d-2)/(d-1)$. On the two
lattices, a separate algorithm computes an interval of width $\eps$
in at most $(1/\eps)^{2+o(1)}$ bit operations.
\end{abstract}

\section{Introduction}
In blocking random sequential adsorption, one particle arrives at each
site. Arrival times are independent and uniform on $[0,1]$. A particle
stays permanently if all neighboring sites are vacant at its arrival
and is rejected otherwise.
The saturation density $\rho$ is the probability that a given site is
occupied at the end of this process.

\paragraph{Main lattice bounds.}
Let $\rho_{\mathrm{square}}$ and $\rho_{\mathrm{honeycomb}}$ denote the
saturation densities on the infinite square and honeycomb lattices.
Using 22 initial vacancy derivatives for the square lattice and 26 for
the honeycomb lattice, we obtain
\begin{equation}\label{lattice}
\latticebounds
\end{equation}
The endpoints are rounded outwards to 18 decimal places.
Section~\ref{num} derives \eqref{lattice} by combining growth counts
with lower bounds on local event probabilities. Appendices~\ref{provenance}
and~\ref{cert} give the enumeration method and exact certificates.

The intervals determine the densities rounded to four and six decimal
places, respectively, as $0.3641$ and $0.379139$. Both contain the
Pad\'e estimates $0.3641323(1)$ and $0.37913944(1)$ of Gan and Wang
\cite{GW}. The uncertainties quoted there are smaller than the errors
we can guarantee.

\paragraph{From a short-time series to saturation.}
Why should derivatives at time zero constrain the final density?
Replaying the arrivals after successive vertex deletions produces a
positive integer $K$. If $V(t)$ is the probability of vacancy at
exponential time $t$, the construction in Section~\ref{deletion} gives
\[
 \rho=\E[1/K],\qquad \E[K^j]=(-1)^{j+1}V^{(j+1)}(0)
 \quad(j\ge0).
\]
Thus the first $N$ derivatives specify the expectation of every
polynomial in $K$ of degree below $N$. A polynomial lying below $1/k$
at every positive integer gives a lower bound on $\rho$, and one lying
above gives an upper bound. Section~\ref{discrete} solves this finite
moment problem. Local configurations force some probability mass at
specific integers. Section~\ref{local} shows how to use this information
without counting overlapping events twice.

\paragraph{Information and computation.}
Two questions arise. How much uncertainty remains if only the first
$N$ derivatives are known? How much work is needed to reach a prescribed
accuracy when the graph itself is available?
For fixed maximum degree $d\ge3$, Theorem~\ref{rate} gives the exact
exponential rate $(d-2)/(d-1)$ of the worst interval width over integer
laws satisfying all degree-based factorial moment bounds. Whether graph
laws have the same worst rate remains open. Section~\ref{face} uses
the faces of the two lattices to strengthen those bounds and constructs
pairs of distributions that still cannot be distinguished by the
available data.

With efficient local access to a bounded-degree graph,
Theorem~\ref{general} gives a deterministic algorithm polynomial in
$1/\eps$ for an interval of width $\eps$. On the square and honeycomb
lattices, Theorem~\ref{plane} counts arrival orders in a finite region
in at most $(1/\eps)^{2+o(1)}$ bit operations. This algorithm uses
the graph directly and requires no derivative data.

\paragraph{Related work.}
Caser and Hilhorst \cite{CH} already described increasing lower and
decreasing upper bounds for nearest-neighbor lattice adsorption and a
hexagonal lattice calculation. Penrose and Sudbury \cite[after Theorem 6]{PS}
attribute a honeycomb lower bound of $0.3596$ to them and obtain $3/8$
there and $1/3$ on the square lattice.
Caser and Hilhorst's subsequent work \cite{CH2} concerns continuum particles. Our analysis uses
the vacancy equation of Penrose and Sudbury \cite[Proposition 2]{PS}
and localization by decreasing paths \cite{Ritchie}. We follow the
derivative convention of Gan and Wang \cite{GW} to compare the
enumerated coefficients with their series.

\section{Preliminaries}
Let $G$ be a simple undirected graph rooted at $o$. Restrict to its
component and fix an integer degree bound $d\ge3$, possibly loose.
Process independent uniform clocks on $[0,1]$ in increasing order.
Write $\rho$ for the final acceptance probability of $o$, hence the mean
saturation density on a transitive graph. Unit rate Poisson attempts
give the same decisions at uniform time $u=1-e^{-t}$ since a rejected
attempt can never succeed later. Write $V(t)$ for root vacancy in
exponential time.

A given simple path of length $r$ has decreasing clocks with probability
$1/(r+1)!$. The probability of such a path from a specified vertex is
at most
\begin{equation}\label{delta}
 \delta_r=d(d-1)^{r-1}/(r+1)!,\qquad r\ge1.
\end{equation}
Almost surely the recursive search through earlier neighbors is finite
at every vertex, simultaneously after any deletions since paths can only
disappear. This defines the process on infinite graphs. Restriction to
any induced region containing the radius-$r$ ball changes $\rho$ by at
most $\delta_r$ under common clocks.

For finite $S$ in $H$ let $Q_{H,S}(u)$ denote joint vacancy up to $u$.
With $S_v=(S\setminus\{v\})\cup N_H(v)$ we have \cite[eq.~(5)]{PS}
\begin{equation}\label{vac}
 -Q'_{H,S}(u)=\sum_{v\in S}Q_{H-v,S_v}(u).
\end{equation}
Indeed the density of first acceptance in $S$ at $v$ is the probability
that $S_v$ is vacant when $v$ arrives, since earlier decisions ignore
$v$. Continuity follows by bounding changes by arrivals in the test set.
Thus the equation iterates to every finite order.

\section{A deletion construction}\label{deletion}
Run greedy selection in $H$. Delete the earliest accepted vertex $v$
in $S$, replace the problem by $(H-v,S_v)$ and replay from the beginning
with the same clocks. Stop if no vertex of the test set is accepted.
Let $D(H,S)$ count deletions and put
\[
 X=D(G,\{o\}),\qquad J=D(G-o,N_G(o)),\qquad K=1+J.
\]
Let $A_i$ count histories starting with $\{o\}$ and adjoining $i$
successive vertices of the current external vertex boundary, so $A_0=1$.

\begin{theorem}
The procedure terminates almost surely. We have
\[
 Q_{H,S}(u)=\E(1-u)^{D(H,S)},\quad
 \Prob(X=k)=\Prob(K=k)/k\quad(k\ge1),\quad \rho=\E(1/K).
\]
With $F(z)=\E z^J$,
\begin{align}
 i!\E\binom Ji=A_i&\le\prod_{h=0}^{i-1}(d+h(d-2)),\label{bound}\\
 -V'(t)&=e^{-t}F(e^{-t}),\quad
 m_i:=\E K^i=(-1)^{i+1}V^{(i+1)}(0).\label{mom}
\end{align}
\end{theorem}
\begin{proof}
For $v\in S$ with clock $s$, the first deletion is $v$ precisely when
the child problem has no acceptance in $S_v$ up to $s$, by the same
earlier decisions as in \eqref{vac}. Deletion times increase strictly.
Tracing who exposed each vertex gives increasing paths from the initial
set. The union bound $|S|\delta_r$ and local finiteness give termination.

Fix a list of $k$ choices legal by test-set membership alone. Inserting
the vertices back in reverse order shows that exactly this complete
list occurs if and only if its clocks increase and the terminal test
set stays vacant in the residual graph. The latter depends only on the
other clocks. Conditional on a positive-probability list its times are
therefore uniform order statistics. The probability all exceed $u$ is
$(1-u)^k$, also for the empty list. Given a complete child list of
length $k-1$, the independent root arrives before all entries with
probability $1/k$. Exactly then $X=k$, otherwise $X=0$.

After deleting a connected set from the root the test set is its external
boundary. Each addition consumes one candidate and exposes at most
$d-1$ others. Iterating \eqref{vac} on the child at zero gives $A_i$
up to sign since every terminal vacancy at zero equals one. Differentiate
the generating function first for $0<u<1$ and use monotone convergence
as $u\downarrow0$ to identify the factorial moment. Finally
$V(t)=\E e^{-tX}$ and all moments are finite by \eqref{bound}.
\end{proof}

Set $a=d-2$, $\gamma=d/a$, $q=a/(a+1)$ and $R=1/q$. Positive summation
of the binomial expansion yields
\begin{equation}\label{mgf}
 F(1+s)\le (1-as)^{-\gamma},\qquad 0\le s<1/a .
\end{equation}
Thus $F$ is analytic for $|z|<R$. The inputs $m_0,\ldots,m_{N-1}$
and $A_0,\ldots,A_{N-1}$ are equivalent by triangular basis change.

\subsection{Support and tails}
On $\mathbb Z^2$ use all horizontal unit edges and all vertical unit
edges for the square lattice. For the honeycomb retain only vertical
edges going up from even $x+y$. Take $o=(0,0)$.

\begin{proposition}
A positive integer $k$ belongs to the support of $K$ exactly when some
connected $k$-set $B$ containing $o$ has external boundary $S$ covered
by neighbors of a finite independent set $I$ outside $B\cup S$.
On both lattices every $k$ occurs and
$-\log\Prob(K\ge k)=\Theta(k)$ as $k\to\infty$.
\end{proposition}
\begin{proof}
Use the complete lists for $X$. Terminal vacancy requires an accepted
blocker for each boundary vertex. Conversely order $B$ parent first
along a spanning tree and require each witness in $I$ to precede all
its residual neighbors. These compatible inequalities have positive
probability and force terminal vacancy.

On the square lattice take the first $k$ vertices from the origin along
$(i,i),(i+1,i)$ in increasing $i$. The two-sided path is the induced
strip $x-y\in\{0,1\}$. For each boundary point on the path use the next
point beyond it. For boundary points in layers $-1,2$ take neighbors
in layers $-2,3$, respectively. Layer differences and path distances
ensure independence. On the honeycomb take $(x,0)$ for $0\le x<k$,
witnesses $(-2,0),(k+1,0)$ and, for each vertical boundary point $(x,y)$,
the point $(x+1,y)$. These last witnesses are spaced at least two apart
within each row and avoid the columns of the end witnesses.

Equation \eqref{mgf} gives the exponential upper tail. For the reverse
bound use square boxes of side $L_0=2$, $L_m=2L_{m-1}+6$ in vertices
with root at the lower left. Reserve an outer frame of thickness two
and a central cross of thickness two. This skeleton is connected even
on the honeycomb since each two-column strip has a vertical edge between
consecutive rows. Span it by any tree and attach the lower left corner
of each of the four recursive boxes by its leftward edge. At size two
span the entire box. If $s_v$ counts descendants including $v$, the
skeleton at scale $i$ has at most $12L_i$ vertices with $s_v\le L_i^2$.
Hence
\[
 \sum_v\log s_v\le\sum_{i=0}^m4^{m-i}12L_i\log(L_i^2)=O(L_m^2).
\]
Require all $n=L_m^2$ box clocks below $1/2$, the external boundary
above $1/2$, and parents earlier than children. Conditional on the clock
ranges the order probability is $\prod_v s_v^{-1}$ by recursion on
independent relative subtree orders. The event thus has probability
at least $\exp(-O(n))$. The earliest remaining box vertex is exposed
and has no earlier remaining neighbor. Thus $K\ge X\ge n$. The least
such $n\ge k$ is at most $25k$.
\end{proof}

\section{Exact discrete optimization and termination}\label{discrete}
Here we impose only finitely many moments. On bounded support the
transformation $\Prob(X=k)=p_k/k$ for $k>0$, with $p_k=\Prob(K=k)$
and remaining mass at zero, gives $\E X^j=m_{j-1}$ for $j\ge1$.
Then $\rho$ is the probability of the union of the events $X\ge i$,
putting the problem in the setting of \cite{Pre}. For consecutive
moments see also \cite[Theorem 4.4]{IKLS}. We give a termination argument
allowing missing degrees and unbounded support.

\begin{theorem}\label{opt}
Given $0=e_1<\cdots<e_n=h$ integral and rational
$b=(1,b_2,\ldots,b_n)$, a rational algorithm decides whether
$\E v(K)=b$, $v(x)=(x^{e_i})_{i=1}^n$, is possible on the positive
integers. If so it returns the infimum and supremum of $\E(1/K)$
and decides attainment.
\end{theorem}
\begin{proof}
For $n=1$ the range is $(0,1]$. Otherwise take the cone $C$ generated
by $v(k)/k^h$ and their limit $u=(0,\ldots,0,1)$. The generators
form a compact set in the plane of last coordinate one, so the cone
is closed and contains every actual moment vector. Any $n$ distinct
finite columns are independent by Descartes' rule of signs.

Run two searches in parallel, increasing the largest node or absolute
integer coefficient. First enumerate nonnegative representations on
$n$ finite columns and accumulate the nodes carrying positive weights.
Once $n$ distinct nodes occur, averaging gives an interior representation.
Conversely an interior point lies inside a small simplex in $C$. Approximate
its vertices by finite conic combinations preserving strict containment.
Thus the point is interior already in a finite truncation. There one can
reserve small positive weights on $n$ independent columns. The remaining
argument uses the full feasible weight polytope on that truncation, since
it is bounded by normalization, and each vertex has independent support
(otherwise perturb in both directions). Decomposing into vertices and
padding supports with zeros proves that enumeration succeeds.

Second, seek a nonzero integer polynomial $c\cdot v(x)$ nonnegative
on positive integers with $c\cdot b\le0$. Its leading coefficient must
be positive and the Cauchy root bound reduces testing to finitely many
integers. Any feasible law must be concentrated on the integer zeros,
at most $n-1$ in number. Solve the full system there, giving either
infeasibility or the unique law. For exterior or boundary points,
separation or support gives such a real polynomial. Preserve its degree
bound, integer zero equalities and any equality at $b$. This rational
linear subspace admits arbitrarily close rational approximations.
Keep the leading coefficient bounded away from zero and all others
bounded, giving a uniform root bound. Strict signs on the remaining
finite test set persist. Clear denominators to finish the second search.

For interior $b$, append $1/k$ to $v(k)$ before scaling and append zero
to $u$. The extended closed cone has a compact fiber over $b$, since
the last moment fixes total scaled weight. Its endpoints are sharp.
Indeed mix a relaxed representation with a proportion $\eta>0$ of
the interior finite representation above. Replace the remaining
coefficient $D$ of $u$ by weight $D/L^h$ at integer $L$. The resulting
moment errors are $O(1/L)$ and can be canceled by the fixed invertible
matrix of positive columns, preserving positivity for large $L$. Let
$L\to\infty$ and then $\eta\downarrow0$.

For a relaxed endpoint $y$, let $\sigma=1$ at the minimum and $-1$
at the maximum. There exists $c$ satisfying
\[
 \sigma(1/k-c\cdot v(k))\ge0,\quad -\sigma c_n\ge0,\quad c\cdot b=y .
\]
Indeed separate $(b,y-\sigma\delta)$ from the extended cone with unit
normals nonnegative on the cone and take a subsequential limit as
$\delta\downarrow0$. The objective component has sign $\sigma$ and
cannot vanish by interiority of $b$. Normalize to obtain the display.
The solution set is compact since an unbounded sequence normalized by
its norm would similarly support $C$ at $b$.

Choose an extreme solution and let $t$ be its last nonzero index
($y>0$ since finite mass is one). The polynomial $1-xc\cdot v(x)$
has at most $t$ positive roots counting multiplicities. If fewer than
$t$ integers are contacts, perturb the first $t$ coefficients in a
nonzero direction preserving all contacts. Small perturbations of
either sign preserve feasibility of the inequalities by the uniform
root bound argument. Both remain optimal by weak duality and averaging,
a contradiction. Thus there are $t$ simple contacts. Starting positive
at zero, signs alternate, forcing consecutive pairs for the lower
bound and an initial $1$ followed by consecutive pairs for the upper.

Enumerate such sets for all $t\le n$ by increasing maximum. Interpolate
the first $t$ coefficients at the contacts and test the inequalities.
By equality in the integrated bound only contacts and possibly $u$
can carry weight. Solve the first $t$ equations on the contacts
(if $t=n$ the infinity inequality is strict). Check nonnegative weights,
the remaining equations and the dual value, allowing only a nonnegative
deficit in degree $h$ when $t<n$. The preceding argument guarantees
success on both sides. Uniqueness on the contacts proves attainment
exactly for zero deficit.
\end{proof}

For consecutive inputs and contact set $T$ of size $t$ the interpolant is
\begin{equation}\label{poly}
 P(x)=\prod_{b\in T}(x-b),\quad H(x)=\frac{1-P(x)/P(0)}x,\quad
 1/k-H(k)=\frac{P(k)}{kP(0)} .
\end{equation}
Here $P(k)\ge0$ for positive integers. The sign of $P(0)$ determines
the side.

\section{Optimal exponential rate with all factorial bounds}
Let $\mathcal F_d$ consist of all laws of nonnegative integer $J$
satisfying \eqref{bound} at every order, interpreting $A_i$ as the
factorial moment. Define $W_N$ as the supremum of the difference in
$\E[1/(1+J)]$ between two such laws agreeing on $A_0,\ldots,A_{N-1}$.
The class contains every graph law above. Its definition continues
to restrict unknown moments beyond the observations.

\begin{theorem}\label{rate}
For fixed $d\ge3$ there are positive constants depending only on $d$ with
\[
 c_d\,q^N/(N+1)\le W_N\le C_d N^{\gamma-1}q^N,\qquad
 \lim_{N\to\infty} W_N^{1/N}=q=\frac{d-2}{d-1}.
\]
\end{theorem}
\begin{proof}
For $q<c<1$ put $z=(1-x)/(1-c^2x)$. The identity
$cz=(c-cx)/(1-c(cx))$ gives a disk automorphism in scaled coordinates.
Thus $G(x)=F(z)$ on $|x|<1/c$ is bounded by
$B=((1-q)/(1-q/c))^\gamma$ by \eqref{mgf}. Write $G=\sum g_jx^j$.
Cauchy's estimate gives $|g_j|\le Bc^j$. Since $z(0)=1$, $g_0=1$ and
\begin{equation}\label{gj}
 g_j=\sum_{i=1}^j\frac{(-1)^i A_i}{i!}(1-c^2)^i
 \binom{j-1}{i-1}c^{2(j-i)}\qquad(j\ge1)
\end{equation}
by expanding $(z-1)^i$. Integrate the series using
\[
 \rho=\int_0^1 F(z)\,dz
 =\int_0^1G(x)\frac{1-c^2}{(1-c^2x)^2}\,dx .
\]
The tail from $N$ is bounded before weighting by $Bc^Nx^N/(1-c)$,
so the integrated error is at most
\begin{equation}\label{error}
 E_N=\frac{Bc^N}{(1-c)(1-c^2)(N+1)}.
\end{equation}
The first $N$ coefficients agree. Taking $c=q(1+1/N)$ for sufficiently
large $N$ gives the upper bound from $2E_N$.

For the converse set $\lambda=\min(1,\gamma-1)>0$ and consider
\[
 F_\pm(z)=\frac{1-q}{1-qz}\ \pm\
 \lambda(1-q)\left(\frac{q(1-z)}{1-q^2z}\right)^N .
\]
The power is bounded by one on $|z|<1/q$ by the same disk identity,
so its $j$th coefficient has absolute value at most $q^j$. Both series
are nonnegative coefficientwise and equal one at $z=1$. Their binomial
moments for $i\ge1$ are bounded by $(1+\lambda)a^i$, since the geometric
law has binomial moments $a^i$. This suffices because
$1+\lambda\le\gamma\le\prod_{h=0}^{i-1}(\gamma+h)/i!$.
The zero of order $N$ at one gives identical inputs. Their integrals
differ by at least
$2\lambda(1-q)q^N\int_0^1(1-z)^N\,dz$, proving the result.
\end{proof}
The construction requires no graph realization. The lower bound addresses
every rule using only these data on $\mathcal F_d$. Neither its transfer
to attainable graph laws nor the same upper rate for unrestricted
finite moment fibers follows from the proof.

\section{Deterministic bit complexity}
Take $\eps=2^{-b}$, $b$ a positive integer, and $L=\log(1/\eps)$.
The output is a rational interval of width at most $\eps$.
Assume distinct vertices have unique sortable binary names and that
name lengths and the bit cost of listing neighbors within distance $m$
are polynomial in $m+1$, uniformly for the graph family considered.
All logarithms are natural.

\begin{theorem}\label{general}
For fixed $d$, time $(1/\eps)^p\,\mathrm{poly}(L)$ suffices, where
\[
 \alpha=\frac{(d-1)^{d-1}}{(d-2)^{d-2}},\qquad
 p=\frac{\log\alpha}{\log R}.
\]
\end{theorem}
\begin{proof}
Use \eqref{gj} with the above rational $c$ for $N$ large enough that
$c\le(1+q)/2$. Replace $\gamma$ in $B$ by $3\ge\gamma$ for a rational
upper bound $\widehat B$ and use it also in \eqref{error}. For each
$j<N$ integrate $x^j$ against the weight by the finite sum
\[
 (1-c^2)\sum_{k=0}^{N-1}\frac{(k+1)c^{2k}}{j+k+1}.
\]
The omitted amount is at most $c^{2N}$ by geometric summation. Add
$\widehat B c^{2N}/(1-c)$ to the error radius. Increase $N$ until twice
the resulting radius is at most $\eps$. Since $\widehat B=O_d(N^3)$
and $c^N\le e q^N$, this requires at most
$(L+2\log L)/\log R+O_d(1)$ terms as $L\to\infty$.
All sums use polynomially many rationals of polynomial bit length,
even using products of their individual denominators.

Compute $A_j$ by storing connected sets of size $j+1$ containing the
root, weighted by their history counts. Start with unit weight.
Send each weight once to each extension by a distinct boundary vertex,
sort the resulting vertex lists and merge equal sets by addition.
The sum at each level is $A_j$. Each weight has $O_d(N\log(N+1))$ bits.

Order neighbor ports by name. Encode a deterministic breadth-first
spanning tree by occupied child slots in breadth-first order, with
$d$ slots at the root and $d-1$ elsewhere, omitting the parent port
and padding missing ports. Decoding from the root reconstructs the set.
Thus the number at level $j$ is at most
$\binom{d+(d-1)j}{j}=O_d(\alpha^j)$, by the binomial probability
bound with success probability $1/(d-1)$. Extension and merge sorting
cost polynomial overhead per set, including the logarithm of the list
length. Summing gives $\alpha^N\mathrm{poly}(N)$ as claimed.
\end{proof}

\begin{theorem}\label{plane}
On the square and honeycomb lattices a deterministic algorithm uses
at most $(1/\eps)^{2+o(1)}$ bit operations as $\eps\downarrow0$.
\end{theorem}
\begin{proof}
Choose the least $r\ge1$ with $2\delta_r\le\eps$. Stirling's formula
and minimality give $r\log r=L+O(r)$ for large $L$. The diamond
$|x|+|y|\le r$ contains the ball on either lattice and has
$M=1+2r(r+1)$ vertices. We compute its exact root probability and
enlarge by $\delta_r$ on each side.

Scan in increasing lexicographic order of $(x+y,x)$. Retain processed
vertices with an unprocessed neighbor. Only the current and previous
diagonals can contribute. On diagonal $s$ the range of $x$ is
$[\lceil(s-r)/2\rceil,\lfloor(s+r)/2\rfloor]$. After processing
through $x=b'$ on that diagonal, remaining active vertices on the
previous diagonal have $x\ge b'$, since forward edges keep $x$ or
increase it by one. The current left endpoint is at least the previous
one, so counting the prefix and suffix gives at most $r+2$ retained
vertices, including the possible overlap in column $b'$.

After $i$ steps count permutations of the processed vertices with
guessed acceptance labels. For each retained vertex store its rank
among \emph{all} $i$ vertices, its label, and whether it has an earlier
accepted processed neighbor. Require the root label to be accepted.
Insert the next vertex in each of the $i+1$ gaps, shifting ranks,
and try each permitted label. All previously processed neighbors
are retained. Reject adjacent accepted labels and update both ends'
earlier-neighbor flags by rank comparison. Forget every vertex with
no future neighbor, including the new vertex if applicable, requiring
each forgotten rejection to have a true flag. Sum weights of identical
states, starting with the empty permutation of weight one.

Insertion preserves all old relative orders. Forgotten vertices have
no future edges and their positions are accounted for by full ranks,
so each counted history admits exactly the transitions specified.
Conversely deleting vertices in reverse scan order recovers a unique
insertion history for each labeled permutation. At completion independence
and an earlier accepted neighbor for every rejection force the unique
greedy labels by induction in arrival order. The final weight divided
by $M!$ is therefore the required finite probability.

There are at most $(4M)^{r+2}$ states per layer since the retained
set is deterministic. Weights are at most $2^M M!$. Insertion,
arithmetic and sorting add polynomial factors in $M$, giving log time
at most $2r\log r+O(r)=(2+o(1))L$.
\end{proof}
This argument uses no moment input. For $d=3$ Theorem~\ref{general}
also gives $p=2$, while for $d=4$ it gives $p\simeq4.710$.

\section{Lattice constraints from terminal vacancy}\label{local}
For connected $B$ containing the root, let $p(B,j)$ be the probability
of $j$ deletions starting from $(G-B,\partial B)$, where $\partial B$
is the external boundary. Equation \eqref{vac} or conditioning on the
first choice in the complete-list formula gives
\[
 (j+1)p(B,j+1)=\sum_{v\in\partial B}p(B\cup\{v\},j).
\]
In particular $p(\{o\},k-1)=\Prob(K=k)$. Keeping one history to a
witnessed set of size $k$ gives the following quantitative constraint.

\begin{proposition}\label{floor}
On either lattice a pair $B,I$ as in the support criterion gives
\[
 \Prob(K=k)\ge \ell_k=
 \frac{d^{\mathbf 1_{\{k>1\}}}}{(k-1)!(d+1)^{|I|}},
\]
where $d$ is the actual degree.
\end{proposition}
\begin{proof}
Condition on witness times $t_b$. Each neighboring site must arrive
later than all its adjacent witnesses for every witness to be a local
minimum. The conditional factor is the minimum of the corresponding
$1-t_b$, at least their product. Multiply over sites and integrate
to get at least $(d+1)^{-|I|}$ for terminal vacancy. In the recursion
keep the chosen child at each stage. The first sum for $k>1$ consists
of $d$ equal terms by symmetry fixing the root (rotations of the
regular square or hexagonal tiling). The successive divisors multiply
to $(k-1)!$.
\end{proof}

Set unlisted floors to zero. Subtract $\sum_k\ell_k\delta_k$ from the
law, where here $\delta_k$ denotes a unit atom. The residual moments
are $b_j=m_j-\sum_k\ell_k k^j$. Applying \eqref{poly} to this positive
measure gives the endpoint candidate
\begin{equation}\label{candidate}
 \sum_k\ell_k/k+\sum_{j=0}^{t-1}[x^j]H(x)\,b_j
 =\E H(K)+\sum_k\ell_k\frac{P(k)}{kP(0)} .
\end{equation}
Missing a contact at even one witnessed integer gives a strict gain.

\subsection{Combining terminal events}
Write $S=\partial D$ for a deleted shape $D$, and let $q_D$ be the
probability that $S$ stays vacant in $G-D$. Iterating the recursion gives
\[
 \Prob(K=k)=\frac1{(k-1)!}\sum_{|D|=k}h_D q_D,
\]
where $h_D$ counts histories ending in the congruence class of $D$.
This is a linear identity. It needs no disjointness between histories.
Within a shape, however, two sufficient events for vacancy may overlap.

Let $C=\partial S\setminus D$. For an independent set $W\subset C$
covering $S$ by adjacency, require each member to precede all its
neighbors. The probability $L(W)$ of these simultaneous local minima
is one for the empty set and zero for a nonindependent set. Otherwise
\[
 L(W)=\frac{\sum_{w\in W}L(W\setminus\{w\})}{|W\cup\partial W|}.
\]
Indeed the earliest clock in this union must belong to $W$, after
which the remaining order is uniform. Intersections use unions of
center sets. On the square lattice we retain a cover only for a positive
increment $L(W)-\sum_{A}L(W\cup A)$, summing over previously retained
covers. The union bound proves validity even when the search stops
early, as for $k=7,\ldots,11$. Each cover must still cover all of $S$.

On the honeycomb expand the product over $s\in S$ of the Boolean
disjunctions of neighboring local-minimum indicators by inclusion and
exclusion. For $k=8,\ldots,12$ the calculation uses rational arithmetic.
For $k=13,15,16,17$ it rounds down in units of $2^{-56}$. The error in
$L(W)$ for nonempty $W$ is at most $2|W|-1$ units by induction.
The recursion averages with total weight at most one. Multiplication
of independent factors on disjoint closed neighborhoods adds at most
their errors plus one unit for rounding. Subtracting an extra $2|W|$
units per negative nonzero term therefore suffices.

Two further constructions allow one center $b$ to have a unique earlier
neighbor $x$ outside $S$, blocked by a still earlier local minimum $y$.
Then $b$ is accepted before its neighbors in $S$. In the first construction
fix a cover and a private neighbor $s\in S$ for each eligible $b$ in it.
Require all other cover members to be local minima, $y$ to be earliest
among the neighbors of $x$, and $s$ to precede all other candidate centers
adjacent to it. Thus no local minimum covers $s$, and the exceptional
center, its earlier neighbor and the blocker are unique. These disjoint
increments apply at square sizes 5 and 6 and honeycomb sizes 8 through 10.

The second construction on honeycomb sizes 8 through 12 requires the
local minima to fail to cover $S$, but to succeed upon adding $b$.
Use $x$ at distance three and a blocking local minimum at distance four
from $D$, counting the union over blockers. For fixed $b$ the choices
of $x$ are disjoint. Choose in advance a family of centers with disjoint
neighbor sets in $S$. Their events are disjoint because the nonempty
uncovered set would have to lie in both neighbor sets. Finite clock
comparisons can be evaluated by counting compatible orders and dividing
by the factorial of the number of clocks. The two constructions may
overlap, so for each $k$ we add only the larger available aggregate
increment to the local-minimum bound. In the data the second
construction wins all three comparisons at sizes 8 through 10.
The floors are subtracted before choosing contacts. Thus a change
in one mass can also change the interpolating polynomial.

\section{Certificates for the lattice bounds}\label{num}
To prove \eqref{lattice}, use the counts, mass floors and contacts
in Appendix~\ref{cert}. For a lower bound, each consecutive pair
$r,r+1$ contributes a nonnegative factor $(k-r)(k-r-1)$ at integer
$k$. For an upper bound the extra contact at $1$ reverses the sign
of $P(k)/P(0)$ on the positive integers. Applying \eqref{candidate}
and rounding the rational values outwards gives the first and last
rows below. The middle row holds the honeycomb floors fixed and omits
the 26th derivative.
\begin{center}\small
\begin{tabular}{lrll}
\toprule
Lattice & $N$ & Lower & Upper\\
\midrule
Square &22&0.364121811276401252&0.364148474771821777\\
Honeycomb &25&0.379139370695043424&0.379139484661390858\\
Honeycomb &26&0.379139426567828750&0.379139484661390858\\
\bottomrule
\end{tabular}
\end{center}
\begin{proposition}
For laws on positive integers subject only to the listed floors and
$N$ moments starting at degree zero, the exact endpoints are sharp.
For even $N$ only the lower endpoint is attained. For $N=25$ only
the upper endpoint is attained.
\end{proposition}
\begin{proof}
For each side solve $\sum_{x\in T}w_x x^j=b_j$ for $0\le j<t$.
The rational checks in Appendix~\ref{cert} give strictly positive weights. When $t=N$,
adding back the floors attains equality. Otherwise $t=N-1$ and
$D=b_t-\sum w_x x^t>0$. Equality would require residual support on
$T$, contradicting this deficit. At integer $M>\max T$ place weight
$D/P(M)$ and subtract $D/((M-x)P'(x))$ from each $w_x$.
Lagrange interpolation preserves all lower moments, and integrating
$P$ gives the missing correction $D$. For large $M$ positivity holds
and the signed objective gap is $D/(MP(0))$ by \eqref{poly}.
\end{proof}

At fixed honeycomb mass floors, adding the 26th derivative reduces
the interval width from $1.140\cdot10^{-7}$ to $5.809\cdot10^{-8}$.
The honeycomb upper certificate uses only 25 contacts at both orders.
The extra moment changes attainment even though its upper endpoint
stays fixed.

The lattice laws have infinite support, so they lie strictly inside
the intervals. Sharpness here concerns the finite constraints alone.
We next ask how much the range can shrink when constraints on every
higher moment are included.

\section{Face constraints and attainable precision}\label{face}
The degree class in Theorem~\ref{rate} ignores short cycles. We now
derive additional inequalities specific to the two tilings. These
inequalities also constrain moments beyond the enumerated orders.

\begin{proposition}
Let $g=4,6$ for the square and honeycomb respectively. Define
\[
 P_g(h)=\sum_{j=0}^{g-1}2^{\min(j,g-2)}h^j/j!,\quad
 H(t)=\int_0^t C(s)\,ds,\quad B(t)=P_g(H(t))-\frac{2t^{g-1}}{(g-1)!},
\]
where $C=B$ for squares and $C(t)=1+\int_0^t B(s)\,ds$ for hexagons.
Then $A_i\le U_i=i![t^i]BC$ for every $i$. The radius of $F$ about
zero is at least $1.63544268828129$ and $2.11529439770824$,
respectively, using the integer sums below.
\end{proposition}
\begin{proof}
Select black squares in a checkerboard coloring, or one face color in
a proper three-coloring of the triangular dual (use $i-j$ modulo three
in a basis at $60^\circ$). In the latter case the remaining edges form
a matching. Each vertex belongs to two blocks, a block being a selected
face or a remaining edge. Unfold from the root into fresh copies,
attaching the other block at every new vertex. Incident edges project
bijectively. Lift each addition along the edge from its oldest previous
neighbor. Projection recovers the history, giving an injection.

Within a face entered at one vertex, successive additions take either
end of the remaining path, with only one choice at the last step.
A vertex born at time $s$ contributes $C(t-s)$ for growth in its
outgoing block. Integrating over $j$ ordered birth times gives
$H(t)^j/j!$ by symmetry. This is exponential counting since a fixed
order has simplex volume $t^i/i!$ for $i$ additions. An edge block
allows zero or one addition followed by face growth.

In each face branch exclude two histories consisting solely of a chain
of $g-1$ steps. Start along either incident face edge and follow the
unselected face on its other side. Each successive step enters a new
block, since around that face the squares belong to distinct black
blocks or hexagon edges alternate with matching edges. The last vertex
projects to a neighbor of the entrance, older than its proposed parent.
The unique route to this copy therefore contradicts the lifting rule.
Proper subbranches are too short to have been excluded already.
This accounts for the subtraction in $B$. Interleaving the two root
branches gives $BC$. For example, at orders 3 and 5 respectively the
unpruned bounds $184,2504$ become $180,2502$.

The polynomial differential systems have analytic local solutions with
nonnegative coefficients by the counting argument. Since $H'\ge1$,
every finite height $h$ has an inverse time $\tau(h)$. Indeed, bounded
$H$ at a finite radius would bound $B,C$ and allow analytic continuation
through the positive endpoint, impossible for a nonnegative series
(expand there and interchange the nonnegative Taylor sums).
Put $V_4=P_4$, $V_6^2=1+2\int_0^h P_6(v)\,dv$ with positive root,
and $T(h)=\int_0^h dv/V_g(v)$. At height $h$ the speeds satisfy
\[
 C(\tau(h))=V_4(h)-\tau(h)^3/3\quad(g=4),\qquad
 C(\tau(h))^2=V_6(h)^2-\int_0^h\tau(v)^5\,dv/30\quad(g=6),
\]
the latter by differentiating $C^2$ in height. Thus $\tau\ge T$.

On $[0,30]$ use mesh $10^{-4}$. Bound speed above using the right
endpoint for $V_g$ and lower sums for $T$ through the left endpoint
in the subtractions. For the integral use left rectangles. With
$L=g!10^{4g}$ round each subtracted contribution down to multiples of
$1/L$ and square roots up to that grid. Round each time increment down
to multiples of $10^{-14}$. The resulting lower sums for $\tau(30)$
are $0.63544268828129$ and $1.11529439770824$ (see
\texttt{radius.py}). Without the subtractions the same grid gives
$0.63375633206440$ and $1.11525086793531$.
Finally $F(1+t)=\sum_i A_it^i/i!$ by nonnegative summation, proving
the radius bounds.
\end{proof}

For laws satisfying these caps, the disk argument in
Theorem~\ref{rate} applies with the uniform bound $P_g(30)V_g(30)$
and $c$ the reciprocal of the certified radius. Thus the upper limits
of the $N$th roots of the corresponding worst widths are at most
$0.611455240$ and $0.472747435$. This gives no matching lower rate.

\subsection{A finite-data obstruction}
Impose all the caps $U_i$ in addition to the finite constraints of
Section~\ref{num}. Take $\eps=10^{-7}$ for square and $10^{-8}$ for
honeycomb as comparison scales suggested by \cite{GW}. Two feasible
laws in each case give the following separations, rounded down.
\begin{center}
\begin{tabular}{rrr}
\toprule
$N$ & Largest support point in the pair & Difference in $\E(1/K)$ divided by $2\eps$\\
\midrule
22 &121&117.664\\
25 &86&4.542\\
26 &90&2.195\\
\bottomrule
\end{tabular}
\end{center}
For each residual support in \texttt{precision\_round3.txt}, solve the
$N$ moment equations on its $N$ nodes and restore the floors.
The rational checks in \texttt{check.py} verify nonnegativity, total
mass, every supplied moment and all caps through one less than the
maximum support point. Higher falling powers of $K-1$ vanish.
Consequently no single estimate has error at most $\eps$ uniformly
over this relaxation. None of these witnesses has integral next
factorial moment, as a lattice history count would require. The
separation neither rules out more accurate lattice estimates nor
establishes sharpness under all caps.

\section{Discussion}
The distinction between depth and moment order can already be seen
on the six-cycle and the infinite chain. The first five inputs coincide:
up to four additions each boundary offers two choices. Yet the radius-three
ball gives $4/9$ on the cycle and $179/420$ on the chain. Indeed the
first cycle arrival leaves a three-vertex path with expected count $5/3$.
For the chain each three-site arm has endpoint vacancy
$1-u+u^2/2-u^3/6$ by \eqref{vac}, and integrating its square gives the
second value. This example also cautions against comparing truncations
solely by their index.

The minimax bounds differ by a polynomial factor. It remains open whether
graph laws exhibit the same worst exponential rate. Further lattice constraints could enforce consistency between different terminal shapes. The time
bound for the planar algorithm allows large memory use. Reducing the
rank information while preserving exact permutation multiplicities
is a separate algorithmic question.

\subsection*{Scope of the Lean formalization}
The Lean~4 library \texttt{RsaMoments} formalizes selected results.
For source code and build instructions, see
\url{https://github.com/satoof2/rsa-moments-lean}.
The verification reported here used
\href{https://github.com/satoof2/rsa-moments-lean/tree/8cc0b6a19224fcc0488ee9615c4ed0cb1ac9ba6f}{commit \texttt{8cc0b6a}}.
All 168 modules passed kernel replay, and the axiom audit found only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

For Theorem~\ref{rate}, \texttt{RateLower.optimal\_rate}
proves both bounds and the root limit for laws subject to all the
factorial moment bounds. The lower bound concerns this class of laws;
it does not establish a matching lower bound for graphs.

For Theorems~\ref{general} and~\ref{plane}, the cost bounds refer to
an explicit model of bit operations. The Lean functions return an
interval representation together with a charge. The proofs relate the
returned values to the mathematical intervals and bound the charges.
The model accounts for binary arithmetic, sequential list operations,
the stopping search and output. It excludes the overhead of computing
the charges themselves and interpreting the output as rational numbers.
The bounds concern the specified operations and do not estimate the
running time of compiled Lean code.

For Theorem~\ref{general}, \texttt{OracleAccess.NameLocalOracle}
states the local assumption preceding the theorem. The graph has
maximum degree at most $d$ and injective binary names. A primitive
maps a name to the list of names of its neighbors, with a charge at
least the total length of the binary names plus one delimiter per
name and a final terminator. Name lengths and these charges are at
most $C(m+1)^e$ within distance $m$ of the root, for constants $C$
and $e$ common to the family. The algorithm reads the root name and
otherwise works only with names returned by the primitive. In the
module \texttt{GeneralFullBits}, the theorem
\texttt{GeneralAlgorithm.theorem5\_full\_bits} fixes, for $d\ge3$, $K$ and $k$
depending on $d$, $C$ and $e$ only. For every such graph and every
$b\ge1$ it proves that the algorithm returns an unreduced rational
center and a nonnegative unreduced radius with positive denominators,
that the limit of the ball probabilities lies within the radius of
the center, that twice the radius is at most $2^{-b}$, and that the
total charge is at most $(1/\eps)^pK(L+1)^k$. The neighbor primitive
enters through its charge and is not implemented.

For Theorem~\ref{plane}, the module \texttt{PlaneFullBits} decides
adjacency on the square and honeycomb lattices from coordinate
differences and parity, so no external neighbor primitive is used.
The function \texttt{PlaneFullBits.solve} returns both endpoints as
signed numerators over a common positive denominator, without
reduction. Its charge also covers coordinate arithmetic in the
diagonal scan, construction and decoding of rank codes, insertion,
rejected branches and merging of equal states. Each scan step is
charged for fixed-width slots whether or not they are used.
With $r$ and $M$ as in the proof of Theorem~\ref{plane},
\texttt{PlaneFullBits.solve\_budget} bounds the total charge by
$(4M)^{r+18}$. For independent uniform arrival times,
\texttt{theorem6\_full\_square} and
\texttt{theorem6\_full\_honeycomb} prove that the root
probability lies in the returned interval, whose width is at most
$2^{-b}$ for every $b$, and that for every $\eta>0$ the total charge
is at most $(1/\eps)^{2+\eta}$ for all sufficiently large $b$.

For Section~\ref{num}, Lean checks the three interval certificates,
including outward rounding, for any probability law satisfying the
specified moment equalities and mass lower bounds. Applying these
certificates to the lattices still requires the higher-order history
counts and the terminal-event estimates as inputs. Independently,
Lean verifies the first ten counts on each lattice and proves, for
independent uniform arrival times,
\[
 \rho_{\mathrm{square}}\ge \frac{17132383}{47713050}>\frac13,
 \qquad
 \rho_{\mathrm{honeycomb}}\ge \frac{57677}{152880}>\frac38.
\]

\clearpage
\appendix
\section{Complete solution of the finite moment problem on the chain}
On the infinite chain $A_i=2^i$ for all $i$, hence $J$ is Poisson with
mean two by expansion at one, and $\rho=(1-e^{-2})/2$, consistent
with \cite[Theorem 12]{PS}. Put $B_1=1$ and for $n\ge2$ define
\[
 B_n=\sum_{i=0}^{n-1}\frac{(-2)^i}{(i+1)!}+
 \frac{(-2)^n}{2(n+1)!}.
\]
\begin{proposition}
With $n\ge2$ inputs and no other restrictions the endpoints are
$B_n$ (attained) and $B_{n-1}$ (unattained), with even subscripts
lower. The width for $n\ge3$ is $2^{n-2}(n-1)/(n!(n+1))$.
For one input the range is $(0,1]$.
\end{proposition}
\begin{proof}
Use the candidate generating polynomial
\[
 G_n(z)=\sum_{i=0}^{n-1}\frac{2^i(z-1)^i}{i!}
              +\frac{2^{n-1}(z-1)^n}{n!}.
\]
Its derivatives through $n-1$ match at one. The coefficient of $z^j$
divided by $2^j/j!$ is, for $h=n-j$,
$\sum_{r=0}^{h-1}(-2)^r/r!+(-2)^h/(2h!)$.
For $h=0,\ldots,5$ these are $1/2,0,0,1/3,0,1/5$.
For $h\ge6$ the partial sum is at least $1/15$ by alternating
remainders and the last half term has magnitude at most $32/720$.
Thus this is a law with $K$ supported on
$T_n=\{1,\ldots,n-2\}\cup\{n,n+1\}$. Its integral is $B_n$.
Equation \eqref{poly} certifies the claimed side, also for $T_1=\{1\}$
using the point mass at one.

On adding one more input the deficit for $T_n$ is $\E P(K)>0$ under
the true law by full support, precluding equality. Mix an arbitrarily
small positive fraction of the true law into the attaining law before
applying the far-point correction of Section~\ref{num} with the remaining
deficit. This ensures positive reserves even at zero-weight contacts.
Taking the far point to infinity and then the fraction to zero proves
sharpness at the next order. Subtraction gives the stated width.
\end{proof}

\section{Enumeration of growth histories}\label{provenance}
The history recurrence of Theorem~\ref{general} suffices for independent
regeneration. To reproduce the larger counts economically, merge shapes
under lattice symmetries including translations preserving the graph.
Root marks can be dropped after initialization since continuations depend
only on the deleted set of the growth history. Each representative
sends its full weight along every distinct boundary choice. Orbit
multiplicities are already included in the weight.

The square computation merged shapes under reflections and axis
interchange, partitioned at size 16 into eight groups and counted six
more additions. The honeycomb computation used integer triples of
sum zero or one, with unit increases from the zero layer and the reverse
edges. This is the hexagonal tiling: projection perpendicular to
$(1,1,1)$ gives three equal edge directions at $120$ degrees and the
zero layer is the triangular translation lattice. A breadth-first
membership code with ordered axes was used through size 19
(5,000,593 shapes). At size 20 two groups were formed, with five
further choices for order 25 and six for order 26. Only counts from
the split size onward are summed. For the first two of six choices,
nonadjacent vertices were counted in one order with weight two:
both were already available and the resulting set is identical.
Adjacent choices retain their legal orders. The code records membership
of each neighbor not already discovered, so the rooted shape can be
reconstructed. Merging fewer equivalent shapes only affects speed.

For a shortcut common to both lattices let $p$ be boundary size,
$e_v$ the number of neighbors of boundary vertex $v$ beyond the closed
growth neighborhood, and $d_z$ the number of boundary neighbors of
such an exterior $z$. Write $E=\sum e_v$. The counts for one, two and
three further steps are
\[
 p,\quad p(p-1)+E,\quad
 p(p-1)(p-2)+(3p-3)E+\sum_v e_v^2+\sum_z d_z(d-2d_z).
\]
Indeed choosing $v$ replaces $p$ by $p-1+e_v$ and adds
$\sum_{z\sim v,\ z\ {\rm exterior}}(d-2d_z)$ to $E$ because newly
exposed neighbors are independent on these triangle-free lattices.
Summing the two-step formula gives the third. Further steps can simply
be expanded recursively. The growth bound \eqref{bound} gives total
counts at most $2^{21}22!$ and $27!/2$, fitting unsigned 128-bit sums.

Converting the counts by
$m_{n-1}=\sum_{j=1}^n \genfrac\{\}{}{}{n}{j}A_{j-1}$, with braces denoting Stirling
numbers of the second kind, agrees with all 45 monomer entries in
\cite[Tables I and II]{GW} after multiplying by $(-1)^n$.
This identity follows by expanding $K^n$ in falling powers and dividing
by $K$. The entries are derivatives, with no further factorial scaling.

The additional signed derivatives are
\begin{align*}
 V_{\rm sq}^{(22)}(0)&=1062165084376895913179648861,\\
 V_{\rm hc}^{(25)}(0)&=-127893758618679054590947853146,\\
 V_{\rm hc}^{(26)}(0)&=4106791100884214143609917156514.
\end{align*}

\paragraph{An alternative enumeration.}
A second implementation uses the brick representation of the honeycomb
and a depth-first traversal on both lattices. To select a starting
vertex and orientation, maximize the tuple of centered coordinate
projections over vertices and lattice frames. Break ties by minimizing
the traversal code. For each direction except the edge to the parent,
record whether the traversal descends to a new vertex. Decoding these
bits from the origin reconstructs the shape, so a code cannot merge
noncongruent sets.

The second implementation groups the first three of the last six
additions by their unordered set. If all three belong to the initial
boundary, all six orders work. With two on the boundary the third
must follow one of its neighbors, giving three orders if it touches
one of the pair and four if it touches both. With just one on the
boundary it must come first, followed by two of its neighbors in
either order or by a chain in one order. Triangle-freeness separates
these cases. We update degrees on the closed neighborhood and use
the three-step identity above for the remaining choices.

Both implementations give the same 48 growth counts in
Appendix~\ref{cert}. The second uses $13\,079\,255$ square shapes
at size 16 and $14\,448\,984$ honeycomb shapes at size 20.

\clearpage
\section{Certificate data}\label{cert}
The following counts, floors and contacts determine all exact endpoints
by \eqref{candidate}. In particular
$\E H(K)=\sum_{i<t} A_i\Delta^i H(1)/i!$ by Newton interpolation
with forward difference $\Delta$. The accompanying program
\texttt{check.py} evaluates the endpoints in rational arithmetic
using both this formula and the moment equations.
\begin{center}\small
\begin{tabular}{rrr}
\toprule
$i$ & Square $A_i$ & Honeycomb $A_i$\\
\midrule
0 & 1 & 1 \\
1 & 4 & 3 \\
2 & 24 & 12 \\
3 & 176 & 60 \\
4 & 1504 & 360 \\
5 & 14560 & 2472 \\
6 & 156768 & 18912 \\
7 & 1852512 & 158544 \\
8 & 23783264 & 1437552 \\
9 & 329070176 & 13969680 \\
10 & 4874845920 & 144533376 \\
11 & 76898357216 & 1584022800 \\
12 & 1285734871520 & 18314804832 \\
13 & 22695759641440 & 222651689904 \\
14 & 421508294003424 & 2837730813264 \\
15 & 8211642378316768 & 37820533962096 \\
16 & 167364445511114976 & 525902538421632 \\
17 & 3560240252651011168 & 7614003311242176 \\
18 & 78878527424904451936 & 114562881881103072 \\
19 & 1816656795391695861216 & 1788392017006200000 \\
20 & 43418078418877652081888 & 28919894073544651008 \\
21 & 1075147693272697666058016 & 483757677458629477872 \\
22 & --- & 8359623688347830509104 \\
23 & --- & 149055118134018605944896 \\
24 & --- & 2739179607322878478939680 \\
25 & --- & 51826780365813127829803008 \\
\bottomrule
\end{tabular}
\end{center}
\noindent Smaller members of contact pairs (add the singleton $1$ on upper rows).
\begin{center}\small
\begin{tabular}{rll}\toprule
$N$ & Side & Pair starts\\\midrule
22 & Lower & $1,3,6,9,12,17,22,28,36,45,57$\\
22 & Upper & $2,4,7,11,15,20,26,34,43,55$\\
25 & Lower & $1,3,5,7,10,13,17,21,26,32,39,49$\\
25 & Upper & $2,4,6,8,11,14,18,23,28,34,41,51$\\
26 & Lower & $1,3,5,7,10,13,16,20,24,30,36,43,53$\\
26 & Upper & $2,4,6,8,11,14,18,23,28,34,41,51$\\
\bottomrule\end{tabular}\end{center}
\clearpage
\noindent Exact mass floors $\ell_k$ (numerator above denominator).
\begin{center}\small
\begin{tabular}{lr@{\quad}c}
\toprule
Lattice & $k$ & $\ell_k$\\
\midrule
Square & 5 & $\dfrac{ 4449964308523983878329171 }{ 153199707593494882320000000 }$\\[7pt]
 & 6 & $\dfrac{ 65710369074440884305055243849 }{ 3192244192798166219313600000000 }$\\[7pt]
 & 7 & $\dfrac{ 6419112022245968004010165528399 }{ 473203256814786992510016000000000 }$\\[7pt]
 & 8 & $\dfrac{ 452834680293237365594763214499260441 }{ 49483456069193294290513010640000000000 }$\\[7pt]
 & 9 & $\dfrac{ 7614143634736939996600756592692032547 }{ 1166767806263083991692096250880000000000 }$\\[7pt]
 & 10 & $\dfrac{ 280069455160873154414662475607215809 }{ 113284859681460006006897830400000000000 }$\\[7pt]
 & 11 & $\dfrac{ 128537433254294330937397210953013841851 }{ 82218665468813473590390848448000000000000 }$\\[7pt]
\midrule
Honeycomb & 8 & $\dfrac{ 207678925803599281411246855797919502028661 }{ 11135207464111795059863790165499576320000000 }$\\[7pt]
 & 9 & $\dfrac{ 87254027138547897619222637076520462716973 }{ 9825183056569230935173932498970214400000000 }$\\[7pt]
 & 10 & $\dfrac{ 257625224182655063013557390126339499710973297733 }{ 46258648189019830398072111331020683555635200000000 }$\\[7pt]
 & 11 & $\dfrac{ 6392555771145675979823109996015066146795474990103617537 }{ 1988831367817225662582200894374730582999584210944000000000 }$\\[7pt]
 & 12 & $\dfrac{ 117873451662311810592379896225885907401795758924040003439249 }{ 60435613189545944821716629677812125590899865210060800000000000 }$\\[7pt]
 & 13 & $\dfrac{ 66047547266385123401 }{ 95876952323105394524160 }$\\[7pt]
 & 15 & $\dfrac{ 661067033269838082479 }{ 3231408393112070704332800 }$\\[7pt]
 & 16 & $\dfrac{ 3395450148201390386581 }{ 30673134356493483638784000 }$\\[7pt]
 & 17 & $\dfrac{ 11722929208852319690579 }{ 213668636605777736368128000 }$\\[7pt]
\bottomrule
\end{tabular}
\end{center}

\noindent Residual supports for Section~\ref{face}. On the attained side use the
contacts unchanged. On the other side replace the pair starts as below,
retain the singleton on upper rows and adjoin the last node.
\begin{center}\small
\begin{tabular}{rllr}\toprule
$N$ & Side & New pair starts & Last node\\\midrule
22 & Upper & $2,4,7,11,15,20,26,33,42,54$ & 121 \\
25 & Lower & $1,3,5,7,10,13,17,21,26,32,39,48$ & 86 \\
26 & Upper & $2,4,6,8,11,14,18,22,27,33,40,50$ & 90 \\
\bottomrule\end{tabular}\end{center}

\clearpage
\bibliographystyle{plain}
\bibliography{references}

@article{CH, author={S. Caser and H. J. Hilhorst}, title={Exact bounds from a new series-expansion method for random sequential adsorption}, journal={J. Phys. A: Math. Gen.}, volume={27}, pages={7969--7979},year={1994},note={\href{https://doi.org/10.1088/0305-4470/27/24/009}{doi:10.1088/0305-4470/27/24/009}}}

@article{CH2,author={S. Caser and H. J. Hilhorst},title={Random sequential adsorption of hard discs and squares: exact bounds for the covering fraction},journal={J. Phys. A: Math. Gen.},volume={28},year={1995},note={\href{https://doi.org/10.1088/0305-4470/28/14/010}{doi:10.1088/0305-4470/28/14/010}}}

@misc{GW,author={Chee Kwan Gan and Jian-Sheng Wang},title={Extended series expansions for random sequential adsorption},year={1997},howpublished={\href{https://arxiv.org/abs/cond-mat/9710340}{arXiv:cond-mat/9710340}}}

@article{PS,journal={The Annals of Applied Probability},volume={15},number={1B},pages={853--889},author={Mathew D. Penrose and Aidan Sudbury},title={Exact and approximate results for deposition and annihilation processes on graphs},year={2005},note={\href{https://doi.org/10.1214/105051604000000765}{doi:10.1214/105051604000000765}}}

@misc{IKLS,author={M. Infusino and T. Kuna and J. L. Lebowitz and E. R. Speer},title={The truncated moment problem on {$\mathbb N_0$}},year={2015},howpublished={\href{https://arxiv.org/abs/1504.02989}{arXiv:1504.02989}}}

@misc{Ritchie,author={Thomas Logan Ritchie},title={Construction of the thermodynamic jamming limit for the parking process and other exclusion schemes on {$\mathbb Z^d$}},year={2004},howpublished={\href{https://arxiv.org/abs/math/0412343}{arXiv:math/0412343}}}

@article{Pre,author={Andr{\'a}s Pr{\'e}kopa},title={{Boole--Bonferroni} inequalities and linear programming},journal={Operations Research},volume={36},pages={145--162},year={1988}}
\end{document}